\documentclass[11pt,a4paper]{article}
\usepackage[top=25mm,bottom=25mm,left=26mm,right=26mm,headheight=14pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo}
\usepackage[scaled=.91]{helvet}

\usepackage{microtype,booktabs,xcolor,fancyhdr}
\usepackage[unicode,colorlinks=true]{hyperref}
\definecolor{ink}{HTML}{172838}
\definecolor{accent}{HTML}{006464}
\definecolor{muted}{HTML}{495E69}
\hypersetup{pdftitle={Low-multiplicity prime divisors of differences from powers of Pythagorean hypotenuses},pdfauthor={},linkcolor=accent,citecolor=accent,urlcolor=accent}
\fancypagestyle{first}{\fancyhead{}}
\newtheoremstyle{pr}{6pt}{6pt}{\itshape}{}{\color{accent}\bfseries}{.}{.6em}{}
\theoremstyle{pr}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\heading}[1]{\par\medskip\noindent{\large\bfseries\color{ink}#1}\par\nobreak\smallskip}
\newcommand{\sect}[1]{\refstepcounter{section}\pdfbookmark[1]{#1}{s\thesection}\par\noindent{\Large\bfseries\color{ink}\thesection.\quad #1}\par\nobreak\smallskip}
\newcommand{\jes}{Je\'smanowicz}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\eps}{\varepsilon}
\newcommand{\cR}{\mathcal R}
\newcommand{\mt}[1]{\textnormal{\texttt{#1}}}
\newcommand{\src}[2]{\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Beal/#1.lean}{\texttt{#2}}}

\newcommand{\Sp}{\mathcal S}
\newcommand{\newsec}[1]{\clearpage\sect{#1}}
\begin{document}
\color{ink}\thispagestyle{first}
\noindent{\sffamily\small\bfseries\color{accent}DIOPHANTINE EQUATIONS \quad / \quad RESEARCH MANUSCRIPT}\par
\vspace{6pt}
\noindent{\fontsize{21}{25}\selectfont\bfseries Low-multiplicity prime divisors of differences\\from powers of Pythagorean hypotenuses\par}
\vspace{5pt}
\noindent{\color{accent}\rule{\linewidth}{.7pt}}
\begin{abstract}\noindent
Let $b$ be either leg of a primitive Pythagorean triangle of hypotenuse $c$.
For every $z\ge9$ and every positive $n<c^z$ supported on the primes of $b$,
we show that $c^z-n$ has a prime divisor outside this support of multiplicity at most eight.
The proof uses the cyclic height theorem of OpenAI and an exact finite computation.
A symmetric bound for a truncated radical reduces the calculation to 908 ordered
choices of $(b,c,z)$. The free variable $n$ need not be a power.
The conclusion gives the large-exponent case of \jes's equation for arbitrary
multiples of primitive triangles. Together with the bounded-exponent theorem
of Pineda Montoya it recovers uniqueness for all positive exponents.
\end{abstract}
\par
\medskip
\sect{The prime divisor problem}
The equation of \jes~\cite{j} asks when powers of two legs of an integer
right triangle add to a power of the hypotenuse. Fix one primitive leg $b$.
If we replace its power by an arbitrary integer with the same allowed prime
divisors, what forces the remaining difference to fail to be a high power?
We study this question by tracking prime multiplicities outside $b$.

Write $\rad m=\prod_{p\mid m}p$, with $\rad 1=1$, and put
\[
  \Sp(b)=\{n\ge1:\rad n\mid b\}.
\]
Sides and exponents in the Diophantine equations are positive integers.
A primitive triangle $(a,b,c)$ satisfies $a^2+b^2=c^2$ and $\gcd(a,b)=1$.
We allow both orders of the legs. For a prime $p$, $v_p$ denotes its exponent
in the factorization of a positive integer.
\begin{theorem}\label{main}
Let $(a,b,c)$ be primitive and $z\ge9$. For each $n\in\Sp(b)$ with $n<c^z$,
there exists a prime $p\nmid b$ such that
\[
                     1\le v_p(c^z-n)\le8.
\]
\end{theorem}
For example, take $(a,b,c)=(3,4,5)$, $z=9$ and $n=2$. The difference
$1\,953\,123$ is divisible by $3$ exactly once. Here $n$ is even but not divisible
by four, a case that requires a separate local argument in Section~\ref{local}.
\begin{corollary}\label{power}
For $z,k\ge9$ and $m,n\in\Sp(b)$ there is no positive integer $h$ satisfying
$c^z=n+mh^k$.
\end{corollary}
\begin{proof}
At every $p\nmid b$ the valuation of $mh^k$ is a multiple of $k$.
\end{proof}
\noindent For instance, on $(5,12,13)$ the integers $m,n$ can each be any product
of powers of $2$ and $3$. Even their exponents need not be related.
The multiplier and the exponents in the original problem reappear only in Section~\ref{app}.

\newsec{A symmetric radical bound and its consequences}\label{bound}
For $N\ge1$ define
\[
   J_9(N)=\prod_{1\le v_p(N)\le8}p .
\]
In particular a factor of multiplicity nine or higher has zero contribution.
We use the following consequence of the cyclic height theorem. Its proof occupies
Sections~\ref{global}--\ref{sum}.
\begin{proposition}\label{radbound}
Suppose that $X+Y=T$ with $\gcd(X,Y)=1$ and that each prime $p\mid T$
satisfies $p\ge5$ and $v_p(T)\ge9$. Then
\begin{equation}\label{height}
                    T^2 < \max\{2^{78},\,2^{69}J_9(XY)^{13}\}.
\end{equation}
\end{proposition}
In particular the bound does not depend on which summand is larger or
which summand is even. Define the product of the primes sought in Theorem~\ref{main} by
\[
    E=\prod_{\substack{p\nmid b\\1\le v_p(c^z-n)\le8}}p .
\]
For $T=c^z$, $D=T-n$, the three numbers $n,D,T$ are pairwise coprime
because $\gcd(b,c)=1$. A prime dividing $c$ is odd and admits a square root
of $-1$, namely $a/b$ in the residue field. It is therefore at least $5$.
We have $J_9(nD)\mid E\rad b$. Since $\rad b\ge2$, the right hand side
of \eqref{height} is at most $2^{69}(E\rad b)^{13}$. Hence
\begin{equation}\label{external}
 E>\frac{c^{2z/13}}{2^{69/13}\rad b}.
\end{equation}
This also gives a lower bound on the product when more than one prime occurs.
If $E=1$, then
\begin{equation}\label{screen}
             c^{2z}<2^{69}(\rad b)^{13},\qquad c^{2z-13}<2^{69}.
\end{equation}
Since $5^{31}>2^{69}$ and $c\ge5$, we obtain $9\le z\le21$.
Also $c^5<2^{69}$, whence $c<2^{14}$. The first test in \eqref{screen}
will be more useful than these separate bounds.

\heading{Comparison with the $abc$ conjecture}
A failure of Theorem~\ref{main} would have $D=mr$ where $m\in\Sp(b)$
and every prime dividing $r$ occurs at least nine times. In particular
$\rad r\le r^{1/9}$. The ordinary radical $R=\rad(nDT)$ would satisfy
\[
 R\le \rad(bc)D^{1/9}<c^2T^{1/9}\le T^{1/3}.
\]
Thus such a failure would have $abc$ quality $\log T/\log R>3$.
The usual $abc$ conjecture with exponent $3/2$ would give $T<K_{1/2}^2$
for an unspecified constant. The explicit inequality $T\le R^3$ would immediately exclude the failure,
but dropping the constant in the usual conjecture would be unjustified.
The spectral estimate
\eqref{screen} supplies an effective bound on $c$ and $z$.

\heading{Why the cutoff is nine}
Replacing $\rad b$ by the upper bound $c$ in \eqref{screen}
gives a useful bound on $c$ only when $2z>13$. The additional restriction $z\ge9$
comes from the local gain at primes of $T$ in Proposition~\ref{radbound}.
We make no assertion that nine is optimal.

\newsec{A finite check on primes outside the leg}\label{finite}
Call an integer \emph{nine-full} if each of its prime divisors occurs at least
nine times. This convention includes $1$. For $D=c^z-n$ write
\[
    D_b=\prod_{p\mid b}p^{v_p(D)},\qquad r=D/D_b .
\]
Then $E=1$ is equivalent to $r$ being nine-full. The following check uses
only integers. The columns in Table~\ref{counts} give counts after each stage.
\par\noindent\textbf{Triangles.}
Generate $c=u^2+v^2<2^{14}$ with $1\le v<u\le127$ coprime and of opposite
parity, taking $b=u^2-v^2$ and $b=2uv$ in turn. For completeness, if the odd leg is
$w$, the coprime integers $(c+w)/2$ and $(c-w)/2$ have square product, so
they are $u^2,v^2$. Retain exactly the triples $(b,c,z)$ satisfying the first
inequality of \eqref{screen}.
\par\noindent\textbf{Integers on the prescribed support.}
For the distinct primes $p_1,\ldots,p_s$ of $b$, generate all products
$n=\prod p_i^{e_i}<T$, including $1$. At a node with partial product $q$,
allow $e_i=0,1,\ldots$ while $q p_i^{e_i}<T$. Unique factorization gives
one visit per integer. Compute
\[
  j=\prod_{\substack{p\mid b\\1\le v_p(nD)\le8}}p .
\]
If $E=1$ then $j=J_9(nD)$. Discard the entry when
$T^2\ge\max(2^{78},2^{69}j^{13})$.
\par\noindent\textbf{Residual test.}
Remove all prime factors of $b$ from $D$. Start at $d=2$. While
$d^9\le r$, test divisibility by $d$. If $d\mid r$, it is prime since all smaller prime factors have
been removed. In this case reject if $d^9\nmid r$, and otherwise remove every
factor $d$. Advance to $d+1$ after each test.
On leaving the loop only $r=1$ passes. No entry passes.
\par\begin{table}[!h]
\centering\small
\caption{Exact counts. The first column of counts distinguishes both leg orders.}\label{counts}
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}rrrr@{}}
\toprule
$z$ & $(b,c,z)$ retained & $n$ generated & Residual tests\\\midrule
9&799&17\,195\,161&760\,826\\
10&65&172\,181&17\,805\\
11&20&44\,130&3\,680\\
12&7&1\,814&730\\
13&6&1\,634&273\\
14&3&529&124\\
15&2&57&57\\
16&2&62&62\\
17&2&65&17\\
18&1&27&9\\
19&1&28&8\\
20--21&0&0&0\\\midrule
Total&908&17\,415\,688&783\,591\\\bottomrule
\end{tabular*}
\end{table}
\par\noindent This completes the finite step in Theorem~\ref{main}.
Section~\ref{verify} describes a separate check of the counts and the last divisibility test.

\newsec{Application to the equation of Je\'smanowicz}\label{app}
\begin{corollary}\label{jes}
For positive $A,B,C,x,y,z$ with $A^2+B^2=C^2$, the equality
$A^x+B^y=C^z$ holds if and only if $x=y=z=2$.
\end{corollary}
\begin{proof}
The reverse implication is immediate. For $z\le8$ we invoke Pineda
Montoya \cite[Theorem 1.2]{pm}, which allows all common multipliers.
Take $z\ge9$, and exchange legs and exponents together so that $x\ge y$.
Write $(A,B,C)=g(a,b,c)$ with $(a,b,c)$ primitive. We must have $x>z$,
since otherwise $A^x+B^y\le A^z+B^z<C^z$ by comparison with the
squares of $A/C$ and $B/C$.
\par
If $g=1$, take $n=b^y$ and $m=1$ in Corollary~\ref{power}, with $h=a$
and $k=x$. This covers every value of $y$. Now take $g>1$.
When $y<z$, division by $g^y$ gives
\[
 b^y=g^{z-y}\bigl(c^z-g^{x-z}a^x\bigr).
\]
Hence $g\in\Sp(b)$ and the parenthesis is a positive divisor of $b^y$.
Corollary~\ref{power} applies again, this time with $m=g^{x-z}$ and $n$
equal to the parenthesis. No multiplier has to be recovered from an integer root.
\par
For clarity we give the elementary exclusions for $y\ge z$, following the
order arguments of \cite[Lemma 2.1]{pm} and \cite[Lemma 2.1]{thl}.
If $y=z$, then $a^x\mid c^{2z}-b^{2z}$. For $p\mid a$ we have
\[
 v_p(c^{2z}-b^{2z})=2v_p(a)+v_p(z).
\]
Indeed, raising $c^2,b^2$ to an exponent prime to $p$ preserves the valuation
of their difference, and each subsequent $p$th power raises it by one by
binomial expansion. At $2$ both squares are $1$ modulo $8$.
Thus $a^{x-2}\mid z$, impossible as $a\ge3$ and $x-2\ge z-1$.
\par
If $x>y>z$ then $g^{y-z}(g^{x-y}a^x+b^y)=c^z$. Every prime of $g$
divides $c$ and is prime to $b$, so the two factors on the left are coprime.
The first is $f^z$ with $f\ge2$. The second equals $(c/f)^z$ but exceeds
$\max(a,b)^z$, a contradiction.
\par
Finally, if $x=y>z$, then $a^x+b^x\mid c^z$. At any prime divisor
of the sum the residue $a/b$ has order four and its $x$th power is $-1$.
Consequently $x=2w$ with $w>1$ odd. The positive integer
$L=(a^{2w}+b^{2w})/c^2$ has all its prime divisors in $c$.
Applying the same valuation argument to $a^2,-b^2$ gives
$v_p(L)=v_p(w)$ at each such prime, so $L\mid w$. But
$L\ge\max(a,b)^{2w-2}/2>w$.
\end{proof}
\noindent\textbf{Relation to earlier work.}
Tian, Hu and Lian \cite{thl} give a spectral proof of Corollary~\ref{jes}.
Pineda Montoya \cite{pm} uses Runge certificates and height comparisons.
Theorem~\ref{main} concerns arbitrary integers supported on a leg.
In particular, the procedure tests neither an exponent of a leg nor a common
multiplier. For example, the main theorem covers $n=2^i3^j<13^z$ on $(5,12,13)$
without imposing the equalities between valuations that would be required
if $n$ came from a specified leg exponent and multiplier.

\newsec{The cyclic height input}\label{global}
We record the precise external result used to prove Proposition~\ref{radbound}.
It is the one-index, hexagonal case of \mt{Cyclic.Global Shape.Local}
in \cite{math}, with parameter $q=4$. This result and its two local rules
are the shared spectral input. The choice of weights below will give
a symmetric bound for arbitrary coprime summands.
\heading{Global inequality}
Let $P,Q\in\overline{\Q}^{\,\times}$ and $R=P/Q$. Let $\cR$ be a finite
set of algebraic numbers containing $R$, avoiding $0,1,-1$, stable under
conjugation over $\Q$ and under inversion. These two invariances suffice
for the inverse stability condition at a primitive cube root of unity.
At $p$ use $v(p)=1$ and $v(0)=+\infty$.
Suppose finitely supported real families $f_p,k_p$ and a real $A_0$ satisfy
\begin{align}
 \log\bigl(|\sigma P|^{2/3}+|\sigma Q|^{2/3}\bigr)&\le A_0
    &&\text{for every complex embedding},\label{arch}\\
  9+\sum_p k_p\log p&\le A_0. \label{cap}
\end{align}
At every $p$ and every embedding into $\overline{\Q}_p$, omit the
embedding symbol and set $\mu=\frac23\min(vP,vQ)$.
Require $\mu\le k_p$ and an admissible gain $\gamma$ with
$f_p\le\gamma+\mu$. The gain may depend on the embedding.
Then, with $\mathcal B=2\log4+2(\tfrac43\log4-\log3)-4.83$,
\begin{equation}\label{cyc}
 \sum_p f_p\log p\le A_0+\tfrac12\log3+
  \max\{0,\log(3|\cR|/2)+\mathcal B\}.
\end{equation}
\heading{Two sufficient local rules}
Write $w=\ind_{p=3}$ and $\delta=w/2$. A jet is a map
$D:\overline{\Q}_p\to\mathbb C_p$ satisfying
\begin{align*}
 v(D(\alpha+\beta)-D\alpha-D\beta)&\ge\min(v\alpha,v\beta),\\
 v(D(\alpha\beta)-\alpha D\beta-\beta D\alpha)&\ge v\alpha+v\beta .
\end{align*}
Every derivative bound below is required for all jets.
\par\noindent\textbf{Inactive rule.}
If $m_0=vR$, $F\ge0$ and $v(DR)\ge m_0-F$, one may take
\begin{equation}\label{inactive}
 \gamma=-\delta+\min\{0,-F+|m_0|/3\}.
\end{equation}
\noindent\textbf{Active rule.}
Take $(\xi,L)=(1,4/3)$ for $p\ne3$ or $(-1,12)$ for any $p$.
If $v(R-\xi)\ge h$, $v(D(R-\xi))\ge h-1$ and $h>3w/2$,
put $\eta=h-w/2$. For $0\le d\le l\le\eta$ and $d\le\eta-1$ one may take
\begin{equation}\label{active}
   \gamma=\tfrac23\bigl(2L^{-1/8}\sqrt{d(2l-d)}-l\bigr).
\end{equation}
Here $D$ denotes a jet, independently of the integer difference used earlier.
These formulas use the constructors \mt{inactive} and \mt{active} in
\src{Cyclic/Local}{Cyclic/Local.lean}. Both choices in the active rule have
zero flag content, and the weight logarithm is $(\log L)/4$.

\newsec{Local estimates for the two summands}\label{local}
Order $X\ge Y$ in Proposition~\ref{radbound}. Choose
$r^2=-X$, $s^2=-T$ and set
\[
 P=r+s,\qquad Q=r-s,\qquad PQ=Y,\qquad
 R-1=2s/Q,\quad R+1=2r/Q .
\]
The set $\cR=\{R,R^{-1}\}$ has size two and satisfies the required invariances,
since conjugation can only change signs of the square roots.
Set $\eps=\ind_{p=2}$. The numbers $P,Q$ are integral. If $p\nmid Y$
they are units. Otherwise $v(P-Q)=\eps$, whence $\mu\le 2\eps/3$.
\heading{Estimates valid for all jets}
The defining inequalities give $D0=0$, $v(D1)\ge0$ and
$v(D(-u)+Du)\ge vu$. Repeated addition and negation give
$v(DN)\ge0$ for integers. If $N\ne0$ and $k=vN$, applying the product
inequality successively to $p^j=p\,p^{j-1}$ and to $N=p^k N_0$ with
$p\nmid N_0$ gives $v(DN)\ge\max(0,k-1)$. Thus for $\alpha^2=N$
\begin{equation}\label{sqrt}
 v(D\alpha)\ge
 \begin{cases}
 -\eps& k=0,\\
 k/2-1-\eps& k\ge1 .
 \end{cases}
\end{equation}
Indeed $v(2\alpha D\alpha)\ge\min(v(DN),k)$.
For nonzero $\beta$, applying the product inequality to $(\alpha/\beta)\beta$ yields
\begin{equation}\label{quot}
 v(D(\alpha/\beta))\ge
 \min\{v(D\alpha)-v\beta,\ v\alpha+v(D\beta)-2v\beta,\ v(\alpha/\beta)\}.
\end{equation}
\heading{Primes of $Y$}
Let $m=vY>0$. Both $r,s$ are units. First suppose $m\ge2\eps$.
Order $P,Q$ as $H,K$ with $vH\ge vK$. If valuations differ then
$vK=v(P-Q)=\eps$. If equal, $m/2\le\eps$ and hence equality holds.
Thus $vH=m-\eps$, $vK=\eps$. Since $K-H=\pm2s$,
\eqref{sqrt} and the jet inequalities give $v(DK-DH)\ge0$.
Also $v(KDH+HDK)\ge m-1$ since $HK=Y$. Subtracting $H(DK-DH)$
gives $v((K+H)DH)\ge m-1$. Since $K+H=2r$, we obtain
$v(DH)\ge m-\eps-1$.
Consequently $v(DK)\ge\min(0,m-\eps-1)\ge\eps-1$.
By \eqref{quot}, $v(DR)\ge vR-1$ for either ordering.
In \eqref{inactive} take $F=1$. Then
\[
 \gamma+\mu+\delta=\min(2\eps/3,-1+m/3)\ge-\tfrac23 .
\]
For $m\ge3$ this contribution is nonnegative. For $3\le m\le8$
we may therefore include $p$ in $J_9(XY)$ even though the estimate at this
prime needs no deduction.

\noindent\textbf{The case $v_2(Y)=1$.}
Here $vP=vQ=1/2$ since unequal valuations would have minimum $1$.
By \eqref{sqrt}, $v(DQ)\ge-1$ and $v(D(2s))\ge0$.
Apply \eqref{quot} to $R-1=2s/Q$. Its three lower bounds are
$-1/2,-1,1/2$. Adding $1$ gives $v(DR)\ge-1$.
Thus $F=1$ still works, and $\gamma+\mu+\delta=-1+1/3=-2/3$.

\newsec{From local gains to the integer bound}\label{sum}
\noindent\textbf{Primes of $T$ or $X$.}
Write $m$ for the nonzero valuation, $h=m/2$ and
$\tau=s$ or $r$ according as $p\mid T$ or $p\mid X$.
Then $P,Q$ are units and $R-\xi=2\tau/Q$ for $\xi=1$ or $-1$, respectively.
From \eqref{sqrt}, $v(DQ)\ge-\eps-1/2$ and $v(D(2\tau))\ge h-1$.
Consequently \eqref{quot} gives $v(D(R-\xi))\ge h-1$, while
$v(R-\xi)=h+\eps$.
For $m\le4$ only $p\mid X$ is possible. Adding $\xi$ and using
\eqref{inactive} with $F=\max(0,1-h)$ gives
$\gamma+\delta\ge-\max(0,1-h)\ge .143m-2/3$.

For $m\ge5$, take $N=m-w$, $l=N/2$, $d=l-1$ in \eqref{active}.
Indeed $h>3w/2$ and $l=\eta$. This gives
\[
 \gamma=N\rho(N,L),\qquad
 \rho(N,L)=\tfrac13\left(2L^{-1/8}\sqrt{1-4/N^2}-1\right).
\]
The rate increases with $N$. To check the four lower bounds below, raise
positive quantities to the eighth power and clear denominators.
\begin{center}\small
\begin{tabular}{rrrc}
\toprule
$N$&$L$& $t$ & $256(1-4/N^2)^4-L(1+3t)^8$\\\midrule
9&$4/3$&.293&$>1.87$\\
9&12&.143&$>.39$\\
8&12&.100&$>99$\\
4&12&.080&$>13$\\\bottomrule
\end{tabular}
\end{center}
Each row proves $\rho(N,L)>t$. At $p\mid T$ we have $p\ge5$ and $m\ge9$,
so $\gamma\ge .293m$. For $p\mid X$ and $m\ge9$ we get
$\gamma+\delta\ge .143m$ since $\delta=w/2$, with the case $p=3,m=9$
given by $.8+.5>.143\cdot9$. For $5\le m\le8$ the last row gives
$\gamma+\delta\ge .08m\ge .143m-2/3$.
At primes outside $XYT$ the prime is odd and all of $r,s,P,Q$ are units.
Use \eqref{sqrt}, \eqref{quot} and $F=0$.

\noindent\textbf{Summation.}
Put $J=J_9(XY)$. The preceding estimates allow the fixed choices
\[
 f_p=.293v_p(T)+.143v_p(X)-\tfrac23\ind_{p\mid J}-\delta,
 \qquad k_p=2\eps/3 .
\]
Assume $T\ge2^{39}$, as otherwise \eqref{height} is immediate.
Set $A_0=(\log T)/3+\log2$. The absolute values of $P,Q$ are
$\sqrt T\pm\sqrt X$ in either order, so concavity of $t^{2/3}$ gives
\eqref{arch}. We have \eqref{cap} since $13\log2>9$.
As $X\ge T/2$, \eqref{cyc} now gives
\[
 \tfrac{77}{750}\log T
 \le\tfrac23\log J+.143\log2+
 \max\{\log6,\tfrac{31}3\log2-4.83\}.
\]
Indeed $\sum_p f_p\log p=.293\log T+.143\log X-\tfrac23\log J-\tfrac12\log3$.
The other $\tfrac12\log3$ occurs on the right of \eqref{cyc}.
The maximum is below $2.333$ since $.69314<\log2<.69315$.
These bounds follow by summing the first five terms of
$2\sum_{j\ge0}3^{-2j-1}/(2j+1)$ and bounding the tail by a geometric series.
Multiplication by $39/2$ gives $2.002\log T<13\log J+69\log2$,
proving Proposition~\ref{radbound}. \hfill$\square$

\newsec{Verification and provenance}\label{verify}
\heading{Reproducing the finite check}
The accompanying files \mt{leg\_support.py} and \mt{crosscheck.py} require
Python 3.9 or later and use only the standard library. Run either from the
directory containing the scripts. Both terminate with an error if they find a
surviving tuple. The output of each successful run is given in \mt{counts.txt}.
\begin{verbatim}
    python3 leg_support.py
    python3 crosscheck.py
\end{verbatim}
The second program generates the triangles by testing an odd leg and a
multiple of four, testing directly whether the sum of their squares is a square. It builds lists of
supported integers by successive expansion rather than recursive search.
For $w=n(c^z-n)$ it obtains $j$ from $\gcd(w,\rad b)$ by removing every
$p$ for which $p^9\mid w$.

The last step of this check uses the product $P_0$ of all primes below
$2^{14}$. Every screened entry satisfies $T^2<2^{69+14\cdot13}=2^{251}$.
If $r$ is nine-full, every prime divisor of $r$ is at most $r^{1/9}<
2^{251/18}<2^{14}$. Therefore, for $s=\gcd(r,P_0)$, it suffices to test
$s^9\mid r$ and that repeated division by $\gcd(r,s)$ leaves $1$.
Conversely those two conditions imply nine-fullness. Both programs gave
the counts in Table~\ref{counts}, including zero survivors.

\heading{Scope of the external results}
In \cite{math}, the namespace \mt{OAI.NumberTheory.Beal} contains the
three results used in \eqref{cyc}. Apply
\src{Cyclic/Bridge}{Cyclic.global\_of\_spectral} to
\src{SpectralBound/Inequality}{Spectral.inequality} and
\src{Cyclic/LocalEstimate}{Cyclic.localBridge}.
The definitions are in \src{Cyclic/Global}{Global},
\src{Cyclic/Cover}{Cover}, \src{Cyclic/Local}{Local} and \src{Jets}{Jets}.
Use shape \mt{hex} and one index. The derivation here includes
$v_2(Y)=1$ and uses a symmetric product. Theorem~\ref{main} and the
finite search in this paper have not been formalized in Lean.
Theorem~\ref{main} uses neither the bounded-exponent result nor the
conclusion of \jes's conjecture. The bounded-exponent result is used
only in Corollary~\ref{jes}.

\noindent\textbf{Disclosure.}
OpenAI Codex assisted in deriving the estimates, drafting the manuscript,
and writing and executing both verification programs.
\end{document}